\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage{microtype}
\usepackage[hmargin=28mm,vmargin=24mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={YURI ODAGIRI},pdfsubject={Preprint},pdftitle={Irrationality exponents and algebraic independence of reciprocal floor series}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\dd}{\delta}
\newcommand{\code}[1]{\texttt{\small #1}}

\allowdisplaybreaks[2]
\title[Reciprocal floor series]{Irrationality exponents and algebraic independence\\ of reciprocal floor series}
\author{YURI ODAGIRI}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25584550}{doi:10.5281/zenodo.25584550}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\begin{abstract}
Let $A>1$ be rational and nonintegral. For a series with terms
$c_j/\fl{A^{3^j}}$ and coefficients in a finite subset of $\Q$, we compute
the irrationality exponent from the infinite support alone. If the nonzero terms
occur at $j_1<j_2<\cdots$, the exponent is the upper limit of
$3^{j_{\ell+1}}/\sum_{k\le\ell}3^{j_k}$. For every rational base $A>1$, including integers, the
coordinates of a finite-alphabet vector sum are algebraically independent over $\overline{\Q}$
exactly when the recurrent coefficient vectors span the ambient rational
space. For integer bases an elementary digit argument proves this
criterion with $3$ replaced by any integer $d\ge2$. For the original
cubic sequence the criterion extends to all real bases greater than one
when the gaps between nonzero vectors tend to infinity. For nonintegral
rational bases we determine the optimal delay $L$ in a polynomial test
on partial sums. If a polynomial value is bounded in absolute value by
a constant times the first omitted reciprocal power, the polynomial
vanishes $L$ terms earlier. For rational polynomials of total degree at
most $D$ this test holds uniformly over sufficiently long words exactly
when $3^{L+1}>D$ in one variable or $3^{L+1}>D+\fl{D/3}$ in two or more
variables. We characterize the finite exponents by a shift inequality
on the ternary Cantor set and realize each with binary coefficients.
The spectrum has Hausdorff dimension
$\log 2/\log 3$ and zero measure in that dimension. We enumerate
its gaps and compute the dimension of each band. Each nontrivial
band has zero Hausdorff measure in its own dimension. The main
theorems are formalized in Lean~4.
\end{abstract}
\maketitle

\section{Finite alphabets}

Consider the two numbers
\[
 \sum_{j\ge1}\frac{1}{3^{3^j}},
 \qquad
 \sum_{j\ge1}\frac{1}{\fl{(3/2)^{3^j}}}.
\]
Their irrationality exponents are $3$ and $2$, respectively. In the first
series the last denominator of a partial sum clears every earlier term.
In the second, using the product of the denominators to clear each
partial sum gives a lower bound for the exponent that turns out to be
sharp. This holds for every nonintegral rational base greater than one,
even with omissions and changes of sign.

For an irrational real $\xi$, write $\mu(\xi)$ for the supremum of
the $\nu$ such that $0<|\xi-p/q|<q^{-\nu}$ for infinitely many
$p/q\in\Q$ with $q>0$. Allowing a fixed positive factor on the right
gives the same supremum. We write $\N=\{0,1,\ldots\}$.

\begin{theorem}\label{main}
Let $A\in\Q\setminus\Z$, $A>1$, and let $(c_j)_{j\ge1}$ take values
in a finite subset of $\Q$. Suppose that its support is infinite,
enumerated as $j_1<j_2<\cdots$. Then
\[
 \xi=\sum_{j\ge1}\frac{c_j}{\fl{A^{3^j}}}
 \quad\text{is irrational and}\quad
 \mu(\xi)=\limsup_{\ell\to\infty}
 \frac{3^{j_{\ell+1}}}{\sum_{k=1}^{\ell}3^{j_k}}.
\]
The equality includes $+\infty$.
\end{theorem}

For the rest of the paper we count terms from zero. Put
\[
 X_n=A^{3^{n+1}},\qquad T_n=\fl{X_n},\qquad
 U_n=\sum_{i<n}\frac{a_i}{T_i},\qquad U=\sum_{i\ge0}\frac{a_i}{T_i}.
\]
Here $a_i$ is either a scalar or a rational vector. In Theorem~\ref{main}
the scalar convention is $a_i=c_{i+1}$. The tails are
controlled by $T_i\ge X_i/2$ and $X_{i+1}=X_i^3$.

\begin{theorem}\label{family}
Let $A>1$ be real and let $a_i$ belong to a finite set $\A\subset\Q^r$.
Suppose either that $A$ is rational or that for every
$L\ge1$ each sufficiently late nonzero vector is followed by at least
$L$ zero vectors. Then the coordinates of $U$ are algebraically independent
over $\overline{\Q}$ if and only if
\begin{equation}\label{detect}
 \text{for every }0\ne u\in\Q^r,\qquad u\cdot a_i\ne0
 \quad\text{for infinitely many }i .
\end{equation}
For integers $B,d\ge2$ the same equivalence holds for
\[
 \sum_{n\ge0} a_n B^{-d^{n+1}} .
\]
\end{theorem}

Condition~\eqref{detect} says that the vectors occurring infinitely often
span $\Q^r$. Necessity follows since otherwise some nonzero rational
linear form takes a rational value at $U$. The sufficiency proof depends on the base.
For integer bases we use the recurrent vectors to isolate a nonzero
coefficient in a polynomial expansion. For arbitrary real bases,
long strings of zeros suffice by an elementary denominator estimate.
For a nonintegral rational base we can dispense with these strings by
using the Subspace Theorem.

In particular, Theorem~\ref{family}
gives transcendence of every series in Theorem~\ref{main}. Splitting the
indices into any finite number of infinite classes gives algebraically
independent subsums of the all-ones series, by taking the corresponding
standard basis vectors as letters.

For a nonintegral rational base, split the all-ones series into the $k$ residue classes
modulo $k\ge1$. These $k$ subsums are algebraically independent.
Each has exponent $3^k-1$ by the geometric sum formula, whereas their
sum has exponent $2$. In particular, the even and odd subsums each have
exponent $8$.

The key step in the independence proof for a nonintegral rational base
is to pass from a relation $P(U)=0$ to exact equalities $P(U_n)=0$ for
all large $n$. The tail bound gives only $|P(U_n)|\ll X_n^{-1}$.
How many further terms must we include for the bound
$|P(U_{n+L})|\le C/X_{n+L}$ to force the equality at $n$?
Theorem~\ref{prefix} gives the optimal delay $L$ for each degree bound,
uniformly over finite words. For degree seven, one further term suffices
in one variable. In two variables $Z_1(Z_1^3-Z_2)^2$ shows why we need
two further terms.

Which exponents can occur as the support varies? Let $\mathcal M_A$
be the set of finite values in Theorem~\ref{main}. On the middle-thirds
Cantor set $C$ let $T$ delete the first ternary digit in the expansion
using only $0$ and $2$. Thus $T(x)=3x$ for $x\le1/3$ and $T(x)=3x-2$
for $x\ge2/3$. In particular $T(1/3)=T(1)=1$.

\begin{theorem}\label{spectrum}
For every nonintegral rational $A>1$ and every $t>0$,
\[
 2/t\in\mathcal M_A
 \quad\Longleftrightarrow\quad
 t\in C\quad\text{and}\quad t\le T^i(t)\quad(i\ge0).
\]
Every such exponent occurs with coefficients in $\{0,1\}$. Moreover,
for $s=\log 2/\log 3$,
\[
 \dim_H\mathcal M_A=s,\qquad \mathcal H^s(\mathcal M_A)=0.
\]
\end{theorem}

An exponent is finite precisely when the gaps in the support are bounded.
If $k$ is the largest number of consecutive omissions occurring arbitrarily
late, then
\begin{equation}\label{bands}
 2\cdot3^k\le\mu(U)\le 3^{k+1}-1.
\end{equation}
Both bounds are attained. The lower endpoint occurs whenever, for
each fixed $L$, every sufficiently late window of length $L$ contains
at most $k$ omissions. The first three bands are $\{2\}$, $[6,8]$
and $[18,26]$. In particular, no exponent lies strictly between $2$ and
$6$. Section~\ref{digitspectrum} proves these assertions and gives a
construction in which some of the omitted terms can be restored.

Even within a band there are gaps. For instance $6$ and $8$ occur
whereas $7$ does not. Write
$M_k=\mathcal M_A\cap[2\cdot3^k,3^{k+1}-1]$.
By a gap we mean an open interval disjoint from $\mathcal M_A$
with both endpoints in $\mathcal M_A$.

\begin{theorem}\label{bandspec}
The test in Section~\ref{gaptest} enumerates all gaps using only
rational arithmetic. One gap is $(13/2,54/7)$. For $k\ge1$ let
$\lambda_k>1$ be the unique solution of
$\sum_{j=1}^{k+1}\lambda_k^{-j}=1$. Then
\[
 \dim_H M_k=s_k:=\frac{\log\lambda_k}{\log3},
 \qquad \mathcal H^{s_k}(M_k)=0.
\]
In particular $\dim_H M_1=\log((1+\sqrt5)/2)/\log3$.
\end{theorem}
The index $k$ limits the number of consecutive zeros in a ternary
expansion. A run of $i$ zeros followed by a $2$ consumes $i+1$ digits,
which accounts for the terms in the equation for $\lambda_k$.

\subsection*{Related results and method}
Bugeaud's construction in the ternary Cantor set
\cite[Theorem 2]{Bugeaud} gives the first example above by taking
$\tau=3$, $\lambda=1$ and scaling by $1/2$. For an integer base $N\ge2$,
Zhang \cite[Theorem 1]{Zhang} treats increasing positive integer
exponents $u_\ell$ with $\liminf u_{\ell+1}/u_\ell\ge2$ and nonzero
rational coefficients of logarithmic height $o(u_\ell)$. Taking
$u_\ell=3^{j_\ell}$ and the coefficients of Theorem~\ref{main} gives
\[
 \mu\left(\sum_{\ell\ge1}c_{j_\ell}N^{-u_\ell}\right)
 =\limsup_{\ell\to\infty}\frac{u_{\ell+1}}{u_\ell}.
\]
For the same support and coefficients, Theorem~\ref{main} replaces
$u_\ell$ in the denominator by $\sum_{k\le\ell}u_k$. Thus every $k$th
index gives $3^k$ in the integer case and $3^k-1$ here.

\smallskip
\noindent\emph{Why the last denominator suffices.}
Here is an elementary proof of this specialization for integer bases.
Clear the finite coefficient alphabet by a common multiple, which leaves
$\mu$ unchanged. Write $X_n=N^{3^{n+1}}$, $|a_n|\le C$ and use the
partial sums $U_n$ above. We have $|U-U_n|\le T/X_n$ for a fixed $T$.
If $i<j$ are consecutive nonzero positions, then $X_iU_{i+1}$ is an
integer and $|U-U_{i+1}|\asymp 1/X_j$, since the term at $j$ dominates
the remaining tail. This proves irrationality and the lower bound.

For the reverse inequality take $r$ above the displayed upper limit,
assumed finite. Given large $q$, choose $n$ minimal with
$X_n^2\ge (2T+1)q$. Then $X_n\ll q^{3/2}$. If $p/q\ne U_{n+1}$, then
\[
 |U-p/q|\ge \frac1{qX_n}-\frac{T}{X_n^3}\ge\frac1{2qX_n}\gg q^{-r}.
\]
Otherwise let $i\le n$ be the last nonzero position and put
$R=N^{3^i}$, $z=a_i$. Then $pR^3=q(vR^2+z)$ for some integer $v$.
Multiplying by $z-vR^2$ gives $R^3\mid qz^2$, so $X_i\le qC^2$ even
after cancellation. For the next nonzero position $j$ we have
$X_j\le X_i^r$ eventually. Hence $|U-p/q|\gg 1/X_j\gg q^{-r}$.
The divisibility step has no such justification for the floors in
Theorem~\ref{main}.

\smallskip
\noindent\emph{Comparison with other independence criteria.}

The criterion of Han\v{c}l, Kristensen and Laursen
\cite[Theorem 2 of the preprint]{HKL} for algebraic independence of
series of rational terms does not apply directly to our representation.
It requires nonzero integer numerators. Even with such numerators,
common denominators in two coordinates give a ratio of maximal
$p$-adic orders at most one in their condition (7). Moreover, keeping
all indices gives $\log T_{n-1}\sim 3^n\log A$. The lower bound in
their (8) then forces the auxiliary sequence to have logarithm $O(3^n)$,
contrary to (9), already for the parameter $3$.

The integer-base argument starts from Knight's proof
\cite{Knight} of the transcendence of the Kempner number
$\sum_{n\ge0}2^{-2^n}$ by isolating binary digits.
With several series, contributions at the chosen exponent may cancel.
We use directional derivatives along recurrent rows to select a
nonzero coefficient before isolating it by the base-$d$ digit sum.

For example, use the rows $(1,1)$ and $(1,2)$ in any order, each
infinitely often. They span $\Q^2$, so the two sums are algebraically
independent for every $B,d\ge2$. For $B\ge3$ the two base-$B$
expansions have identical digit supports. Kaneko's criterion
\cite[Theorem~2.1]{Kaneko} requires successive nonzero digit counts to
grow more slowly than every positive power of the preceding count.
His common-support criterion \cite[Theorem~3.2]{KanekoGrowth} uses
positive integer coefficients $t_i(n)$ on the support and requires
$t_2(n)/t_1(n)^M\to\infty$ there for every $M>0$.
Here that ratio is at most two.

For integer bases and periodic coefficient vectors of period $p$,
splitting the sum into residue classes gives
\[
 \sum_{n\ge0}a_n B^{-d^{n+1}}
 =\sum_{i=0}^{p-1}a_i f_{d^p}(B^{-d^{i+1}}),
 \qquad f_q(z)=\sum_{j\ge0}z^{q^j}.
\]
This reduces the question to values of a single Fredholm series,
as in Loxton and van der Poorten~\cite[Theorem~3]{LvP}.

Nishioka \cite[Theorem~1]{Nishioka} treats one Fredholm series
$\sum_{n\ge0}\sigma_{d,n}z^{d^n}$ for each $d=2,3,\ldots$, allowing
a finite alphabet of nonzero algebraic coefficients for each $d$
and any algebraic argument $0<|z|<1$. Theorem~\ref{family} treats
several series with the \emph{same} $d$ at $z=1/B$, allowing arbitrary
finite rational alphabets, including zeros, without assuming periodicity.

\smallskip
\noindent\emph{The nonintegral case.}
For consecutive indices the product bound gives only exponent two.
It leaves both the upper bound and transcendence open. We address both
questions by estimating two degrees of a polynomial relation among
integer sequences. For a fixed nonzero polynomial, nonvanishing and the
growth estimate \eqref{growth} are special cases of
\cite[Corollary 3.1]{Companion}. We give a direct proof here. The
estimates with variable integer multipliers let us rule out two
simultaneously small linear forms in a rational approximant's numerator
and denominator. They also let us eliminate subsequent floors from
relations among the coordinates of a partial sum. To determine the
optimal delay we start the calculation several terms before the prefix
under test. This puts the prefix and the longer sum in a single window.
For polynomials of total degree at most $D$ in several variables,
cancellation between $T_i^{-3}$ and $T_{i+1}^{-1}$ accounts for the
extra $\fl{D/3}$ in Theorem~\ref{prefix}.

\section{Two degrees of a relation}\label{degrees}

Write $A=a/b$ in lowest terms, $a>b>1$. For a positive integer $m$ set
$x=A^m$ and $H=\log x$. Fix distinct positive integers $e_1,\ldots,e_k$
and put
\[
 y_i=\fl{x^{e_i}},\qquad \epsilon_i=y_i-x^{e_i}.
\]
The corresponding indeterminates are $X,Y_i,E_i$. In
$\mathcal R=\Q[X,Y_1,\ldots,Y_k]$ give $X$ weight $1$ and $Y_i$ weight
$e_i$. Write
\[
 \sigma F=F(X,(X^{e_i}+E_i)_i),\quad
 d(F)=\deg_X F,\quad \dd(F)=\deg_X\sigma F.
\]
The $E_i$ also have weight $e_i$. The substitution and its inverse
preserve the spaces of bounded weighted degree. For a nonzero row we
take the maximum of each degree over its nonzero entries. Throughout,
the degree of the zero polynomial is $-\infty$. At the real place the
errors are bounded, so the relevant degree is $\dd$. At primes dividing
$b$, the floors are integral and $|x|_p>1$, so the relevant degree is
$d$. The assumption $b>1$ lets us control both.

\subsection{Sequences and the product inequality}
Whenever an estimate fails infinitely often, we can work along a
subsequence of the exceptional indices. For any countable list of
rational sequences, refine this subsequence so that each polynomial
in any finite number of the sequences, with rational coefficients,
is eventually zero or eventually nonzero. This follows by successive
infinite restrictions and a diagonal choice. Modulo eventual equality,
the generated ring is an integral domain. We use its fraction field
and evaluate fractions sufficiently far out. Finite-valued sequences
in the list are eventually constant. Further infinite restrictions
preserve all these decisions.

In Lemmas~\ref{degree} and~\ref{graph} we assume that $x$, all the
$y_i$ and all the $z_j$ have undergone this diagonal selection together.
Kernels, independence and limits in these lemmas refer to the selected
subsequence. In particular, a nonzero element of the generated ring
can vanish only finitely often.

Let $S$ consist of the real place and the primes dividing $ab$, with
$|p|_p=p^{-1}$. We will use the following consequence of the Subspace
Theorem in the form of Schlickewei given in \cite[Theorem 1.1]{Evertse}.
Suppose a $B$-dimensional rational space of sequences has a basis of
$S$-integers with projective logarithmic height $O(H)$, and no nontrivial
rational combination of that basis vanishes infinitely often. For every
$v\in S$ independently choose a rational basis $f_{v,1},\ldots,f_{v,B}$
of the space. Then
\begin{equation}\label{product}
 \liminf_{m\to\infty}\frac1H
 \sum_{v\in S}\sum_{j=1}^B\log |f_{v,j}(m)|_v\ \ge 0 .
\end{equation}
Indeed, multiply the starting vector by a common $S$-unit to clear the
denominators, then divide by the gcd to obtain a primitive vector.
The first operation preserves the product. Division by the gcd $g$
multiplies it by $(\prod_{p\notin S}|g|_p)^B\le1$, by the product
formula. The maximum norm of this vector
is at most $\exp(CH)$ for a fixed $C>0$. A product below $\exp(-\eta H)$
would put the vector into a finite union of proper rational subspaces
by the cited theorem with $B$ forms in $B$ variables and exponent
$\eta/C$. Each subspace is eventually avoided. For $B=1$ the product
formula suffices. All our initial columns are products of bounded powers
of $x$, the $y_i$ and integers of size $\exp(O(H))$, or fixed sums of
such products. A common fixed integer clears rational constants.

\subsection{A principal kernel}

\begin{lemma}\label{degree}
Suppose $z_1,\ldots,z_s$ are integer sequences with
$|z_j|\le x^{c+o(1)}$, $c\ge0$. Suppose the kernel of
\[
 \mathcal R^s\longrightarrow \{\text{sequences modulo eventual equality}\},
 \qquad F\longmapsto\sum_j F_j(x,y)z_j
\]
is generated by a single nonzero row $G$, with some entry not divisible
by $X$. Then
\begin{equation}\label{price}
 \dd(G)+\frac{\log b}{\log A}d(G)\le (s-1)c .
\end{equation}
\end{lemma}

\begin{proof}
If $s=1$ and $z_1$ is eventually zero, then $G$ is a unit and the
claim is immediate. In every other case the image has positive
dimension for large degree bounds, as the count below shows.
Let $L_N$ be the space of weighted degree at most $N$, $B_N=\dim L_N$,
and let $D$ be the largest weighted degree of an entry of $G$.
The kernel on $L_N^s$ is precisely $L_{N-D}G$, by additivity of
weighted degree on products. We have $B_N\asymp N^{k+1}$ by bounding
the weighted simplex between two boxes. Also $B_N-B_{N-D}=O_D(N^k)$,
by fixing the floor exponents and counting possible powers of $X$.

\smallskip
\noindent\emph{The vector and the forms.}
Keep $N\ge D$ fixed. The image has dimension $b_N=sB_N-B_{N-D}$.
Two lists spanning it, indexed by $1\le j\le s$ and
$h+\sum e_i\alpha_i\le N$, are
\[
 u_{j,h,\alpha}=z_j x^h y^\alpha,\qquad
 v_{j,h,\alpha}=z_j x^h\epsilon^\alpha .
\]
Choose a basis $u_1,\ldots,u_{b_N}$ from the first list.
Use $\mathbf u(m)=(u_1(m),\ldots,u_{b_N}(m))$ in \eqref{product}.
Its entries are $S$-integers, with common denominator dividing $b^{mN}$
and numerators of size $\exp(O_N(H))$. The diagonal choice ensures that
no fixed nonzero rational form vanishes infinitely often on these vectors.

For each place $v$ we now specify a basis of forms. Use the first list
at the finite places and the second at infinity. For each monomial of
weight at most $N-D$, delete the pivot of its product with $G$ (with
$\sigma G$ in the second list). Choose the pivot of $G$ by the following
rule, breaking ties lexicographically by the remaining exponents and then
by component.
\[
\begin{array}{c|c|c}
 \text{place} & \text{choice of }X\text{ exponent} & \text{exponent chosen}\\ \hline
 \infty & \text{largest in }\sigma G & \dd(G)\\
 p\mid b & \text{largest in }G & d(G)\\
 p\mid a & \text{smallest in }G & 0
\end{array}
\]
The last entry uses the hypothesis on divisibility by $X$. Multiplication
by any common monomial preserves each ordering. Thus the deleted
positions are distinct and triangular elimination leaves a basis.
Explicitly, for each retained entry $f$ express its polynomial row
modulo $L_{N-D}G$ in the chosen $u$-basis, first replacing $E_i$ by
$Y_i-X^{e_i}$ if necessary. If its coordinates are $(c_{f,i})_i$,
the form is $\sum_i c_{f,i} Z_i$. These coefficients are rational,
independent of $m$, and the matrix is invertible at every place.

\smallskip
\noindent\emph{Summing the weights.}
The logarithmic bounds at the finite places are $h\log |x|_p$ since
the $z_j,y_i$ are integral. At infinity they are $(h+c+o(1))H$
since $|\epsilon_i|\le1$. For the complete lists the $h$-terms sum
to zero by the product formula. In the deleted positions the contribution
of the common multiplier also cancels. The extra weight of the pivot
per deletion, apart from the $c$-term, is
\[
 \dd(G)H+d(G)\sum_{p\mid b}\log|x|_p
 =\dd(G)H+d(G)m\log b .
\]
Only $b_N$ copies of the $c$-term remain. Consequently the sum in
\eqref{product}, divided by $H$, is at most
\[
 b_N c-B_{N-D}\left(\dd(G)+d(G)\frac{\log b}{\log A}\right)+o(1).
\]
A negative constant term would contradict \eqref{product}.
Divide by $B_{N-D}$ and let $N$ tend to infinity.
\end{proof}

\begin{cor}\label{free}
The sequences $x,y_1,\ldots,y_k$ are algebraically independent over
$\Q$ on every subsequence chosen as above. In particular every fixed
nonzero polynomial in these variables is eventually nonzero on the
full sequence.
\end{cor}
\begin{proof}
The powers $x$ are distinct. If a first floor is algebraic over the
preceding variables, take its minimal polynomial over their fraction
field and clear denominators primitively. By Gauss's lemma it generates
the full kernel in this shorter list of variables. It has no common
factor $X$. Lemma~\ref{degree} with $s=1$ and $z_1=1$ gives both
degrees zero, since $b>1$. Differentiating $\sigma G$ in $X$ and
undoing the substitution gives
$\sum_i e_iX^{e_i-1}\partial_{Y_i}G=0$. Here $G$ itself is independent
of $X$, so the distinct exponents force all partial derivatives to
vanish. This contradicts the choice of a minimal polynomial. An infinite
set of zeros would give a subsequence contradicting the same argument.
\end{proof}

\subsection{Adjoining the value of a polynomial row}
Write $K=\Q(x,y_1,\ldots,y_k)$ in the sequence field. We now let
the new coordinate have a different size from the others.
\begin{lemma}\label{graph}
Suppose the integer sequences $z_1,\ldots,z_s$ are linearly independent
over $K$, with $|z_j|\le x^{c+o(1)}$. If $F\in\mathcal R^s$ is nonzero
and $v=\sum_j F_j(x,y)z_j$ satisfies $|v|\le x^{t+o(1)}$, then
\[
 \dd(F)-(s-1)c\le t.
\]
\end{lemma}
\begin{proof}
The kernel for $(-v,z_1,\ldots,z_s)$ consists exactly of multiples of
$(1,F)$, by Corollary~\ref{free} and independence. The added column is $S$-integral after a fixed denominator is cleared.
Delete the pivot in the first component at every finite place. At the
real place delete a pivot in a component of $F$ attaining $\dd(F)$.
One can put that component first in the ordering before comparing
exponents. Each order is still preserved by monomial multiplication.
The same count as in Lemma~\ref{degree} gives
\[
 0\le B_N(t+sc)-B_{N-D}(c+\dd(F)),
\]
where $D$ is the maximum weighted degree of the entries of $(1,F)$.
The limit proves
the assertion.
\end{proof}

For $F\ne0$ a single polynomial we obtain
\begin{equation}\label{growth}
 |F(x,y)|=x^{\dd(F)+o(1)} .
\end{equation}
The upper bound follows from $|\epsilon_i|\le1$. Any fixed loss in
the lower bound along a subsequence contradicts Lemma~\ref{graph}
with $s=1$ and $z_1=1$.

\section{Two approximants at a signed ternary index}\label{pade}

Fix a word $a_0,\ldots,a_{L-1}$ of rational coefficients. Its admissible
indices are
\[
 \calD_L=\left\{\sum_{j<L}\eta_j3^j\ \middle|\
 \eta_j\in\{-1,0,1\},\ \eta_j=0\text{ if }a_j=0\right\}.
\]
Use indeterminates $u_j$ and write
\[
 \frac VW=\sum_{j<L}\frac{a_j}{X^{3^j}-u_j},
 \qquad W=\prod_{j<L}(X^{3^j}-u_j),\qquad N=\deg_X W .
\]
Keep the full denominator, even at zero letters. All degrees in this
section are taken in $X$ over $\Q[u_0,\ldots,u_{L-1}]$. Write
$\rho(q,p)=Vq-Wp$.

\begin{lemma}\label{frame}
For each $h\in\calD_L$ with $h\ge0$ there are two polynomial rows
$(q,p),(r,s)$ with determinant $qs-rp$ nonzero and independent of $X$,
such that
\[
\begin{array}{ll}
 \deg q\le h, & \deg\rho(q,p)\le N-h-1,\\
 \deg r\le h-1, & \deg\rho(r,s)\le N-h .
\end{array}
\]
In fact $\deg q=h$, and $r\ne0$ when $h>0$.
\end{lemma}

\begin{proof}
The identity $r\rho(q,p)-q\rho(r,s)=W(qs-rp)$ forces the asserted
degree of $q$. If $r=0$, then $qs$ is a nonzero constant in $X$ and
$h=0$. At index zero the rows $(1,0),(0,1)$ always work.

We construct the rows by induction on $L$. For a positive index,
remove the lowest digit and divide the remaining sum by three.
The old index is nonnegative since a negative value could not become
positive by tripling and adding at most one. Apply induction to the
shorter word, then replace $X$ by $X^3$ in every polynomial.
For this step only, denote the resulting numerator, denominator and
rows by $V,W,(q,p),(r,s)$, and write $n=\deg W$ and $H$ for three
times the old index. Thus for the two rows the denominator degrees
are at most $H,H-3$ and the residual degrees are at most
$n-H-3,n-H$. A positive lowest digit will require interchanging the
two rows before the next calculation.

Let $u$ be the fresh indeterminate, $c$ the new letter and $D=X-u$.
The new numerator and denominator are $DV+cW,DW$. Denote their
residual by $\rho'$. In whichever order the rows have been taken, put
\[
 k=qs-rp,\quad R=r(u),\quad Q=q(u),\quad
 f=Rq-Qr,\quad g=Rp-Qs+c f/D,\enspace \lambda=k-c(f/D)(u).
\]
Here $D\mid f$. The polynomial $\lambda$ is nonzero since at $u=0$
it specializes to $k$ by the absence of a linear term in the cubed
polynomials. Set
\[
 F=(f,g),\qquad B=(Dr,Ds+cr),\qquad D\,C=cR F+\lambda B .
\]
Both coordinates of $C$ are polynomials. In the second coordinate this
follows from $g(u)=-\lambda$. Direct expansion gives
\begin{align*}
 \det(F,B)&=DRk,& \det(C,B)&=cR^2k,&\det(F,C)&=\lambda Rk,\\
 \rho'(F)&=D\{R\rho(q,p)-Q\rho(r,s)\},&
 \rho'(B)&=D^2\rho(r,s),\\
 D\rho'(C)&=cR\rho'(F)+\lambda\rho'(B).
\end{align*}
For clarity, the bounds for the new rows are displayed below.
Each degree pair lists the degree of the first coordinate, followed
by that of the new residual.
\[
\begin{array}{c|c|c|c|c}
\text{index}&\text{first row}&\text{bounds}&\text{second row}&\text{bounds}\\ \hline
 H-1&C&(H-1,n-H+1)&B&(H-2,n-H+2)\\
 H&\lambda F+QC&(H,n-H)&C&(H-1,n-H+1)\\
 H+1&B&(H+1,n-H-1)&C&(H,n-H)
\end{array}
\]
In the first two lines we use the original order, with $H>0$,
so $R\ne0$ by induction and freshness of $u$. The bounds for $C$
follow by dividing by $D$. In the middle line one also uses
\[
 D\rho'(\lambda F+QC)
 =\lambda R D^2\rho(q,p)+QcR\,\rho'(F).
\]
In the last line interchange the two old rows first. Then
$\deg r=H$ and $\deg\rho(r,s)\le n-H-3$, which give the indicated
bounds for $B$ and $C$. Again $R\ne0$, including when $H=0$.
The determinants in the three lines are $cR^2k,\lambda^2Rk,-cR^2k$
in the respective orders. A nonzero digit requires $c\ne0$.
Since the new denominator has degree $n+1$, the table proves the
induction step.
\end{proof}

\section{From finite windows to the irrationality exponent}\label{approx}

\begin{prop}\label{separation}
Fix a finite alphabet in $\Q$ and a width $L$. For all sufficiently
large $m$, every word of this length, every positive $B\in\calD_L$,
and all integers $p,q$ satisfy
\[
 1\le q\le x^{B-1}\quad\Longrightarrow\quad
 \left|q\sum_{j<L}\frac{a_j}{\fl{x^{3^j}}}-p\right|\ge x^{-B-1},
 \qquad x=A^m .
\]
\end{prop}

\begin{proof}
On an infinite sequence of exceptions fix the word and $B$ by finiteness.
Call the sum $R$. Both $p$ and $q$ are $O(x^{B-1})$. Take the rows
of Lemma~\ref{frame} at $h=B$, denoting them by $(Q_i,P_i)$,
$i=1,2$. Substitute $u_j=X^{3^j}-Y_j$. Applying $\sigma$ now amounts
to replacing $u_j$ by $-E_j$. This change of sign is injective, so
the determinant remains a nonzero polynomial and the degrees in $X$
are preserved in the shifted coordinates. Evaluate at the actual
power and floors.
The shifted degrees of $Q_1,Q_2$ are respectively $B$ and at most
$B-1$, and $W(x)\asymp x^N$ after evaluation. The residual bounds give
\begin{equation}\label{twoforms}
 |Q_i p-P_i q|\le |Q_i|\,|p-qR|+q|Q_iR-P_i|\ll x^{-1}.
\end{equation}
Make the diagonal selection of Section~\ref{degrees} for $x$, the
floors and both $p$ and $q$. If $p,q$ are
independent over $K$, Lemma~\ref{graph} applied to the first form
would give $B-(B-1)\le-1$.

Otherwise the kernel for $(p,q)$ has a primitive generator
$G=(G_1,G_2)$ by clearing a fraction in $K$ and using Gauss's lemma.
Choose one of the two forms with coefficient row $F$ such that
$\Delta=\det(G,F)\ne0$. For $z=(p,q)^{\mathsf T}$, the two entries
of $\Delta z$ are $-G_2 Fz$ and $G_1 Fz$. By \eqref{growth},
$|\Delta(x,y)|=x^{\dd(\Delta)+o(1)}$ with $\dd(\Delta)\ge0$.
Dividing the bounds from \eqref{twoforms} by $|\Delta(x,y)|$ thus gives
$\max(|p|,q)\le x^{\dd(G)-1+o(1)}$.
If $\dd(G)=0$ this contradicts $q\ge1$. Otherwise
Lemma~\ref{degree} with $c=\dd(G)-1$ is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Clear a common denominator of the letters. Multiplication by a fixed
nonzero rational number preserves the irrationality exponent, since
in either direction the error scales by a constant and the denominator
increases by at most a constant factor.
Put $M_n=\sum_{i<n,\ a_i\ne0}3^i$ and denote the stated upper limit
by $G$. The denominator of $U_n$ divides a product bounded by $A^{3M_n}$.
If $a_n\ne0$, the tail $U-U_n$ has absolute value between two positive
constant multiples of $X_n^{-1}$ for all large $n$, since the terms
after the first contribute $O(X_n^{-3})$. As $2M_n<3^n$, these
approximations exclude rationality by the elementary lower bound for
the distance between two distinct rationals. For every $0<\nu<G$,
infinitely many $n=j_{\ell+1}-1$ satisfy $3^n>\nu M_n$. For these $n$,
writing $U_n=p_n/q_n$ in lowest terms gives
\[
 0<|U-U_n|\ll A^{-3\cdot 3^n}\le A^{-3\nu M_n}\le q_n^{-\nu}.
\]
These approximants take infinitely many distinct values since they
converge to $U$ without reaching it. Thus $\mu(U)\ge G\ge2$. Both
irrationality and this bound hold for every real $A>1$, and settle
the case $G=\infty$.

Fix $G<r<s$. For every sufficiently large $n$,
$3^n\le rM_n$ by looking ahead to the next nonzero term, before which
$M_n$ does not change. For a window starting at $n$, let
$D_i=\sum_{j<i,\ a_{n+j}\ne0}3^j$. Since $M_{n+i}=M_n+3^nD_i$,
\[
 3^i\le r(D_i+1/2).
\]
For every $-D_L\le t<D_L$ some signed index $B$ in the window satisfies
\begin{equation}\label{gap}
 t<B,\qquad B-t\le (r-2)|t|+r/2 .
\end{equation}
To see this, build the signed sums in increasing order of the powers.
On adding a nonzero position of weight $e$ to a list of mass $D$,
take three copies translated by $-e,0,e$. Their enclosing intervals
are disjoint since $e>2D$. Within a copy, translating back can only
decrease the absolute value of the argument. In a gap, including its
left endpoint, one has $|t|\ge D$ and the next endpoint is at distance
at most $e-2D\le(r-2)D+r/2$. This proves \eqref{gap} inductively,
starting from the singleton $\{0\}$.

Choose $K\ge1$ with $(s-r)K>3r+4$ and $L$ with $3^L>s(3K+3)$.
For every sufficiently large positive integer $v$ take $n$ so that
$X_n^K\le v<X_{n+1}^K$. Write $x=X_n$ and $v=x^u$, so $K\le u<3K$.
Then $D_L\ge 3^L/r-1/2>u+2$. Applying \eqref{gap} at $u+2$ gives
\[
 u+2<B,\qquad B+u+3\le ru+5r/2+1<su .
\]
If $|U-p/v|<C v^{-s}$ for a fixed $C$, write $p/v-U_n=P/Q$ with
$1\le Q\le vx$ using the product bound on the prefix. The window
$R=U_{n+L}-U_n$ satisfies
\[
 Q\le x^{u+1}<x^{B-1},\qquad
 |R-P/Q|\le Cv^{-s}+O(x^{-3^L})<xv^{-s}\le x^{-B-1}/Q .
\]
This contradicts Proposition~\ref{separation} with $m=3^{n+1}$.
Letting $s$ decrease to $G$ finishes the proof.
\end{proof}

\section{Independence from the subsequent floors}\label{projection}

For the polynomial test we need to distinguish the floors used to form a
prefix from those in the next several terms. We first prove two algebraic
facts about the substitution
$Y_i\mapsto X^{3^i}+E_i$, now with $0\le i<l$.

\begin{lemma}\label{short}
Let $R\le l$ and $M=3^R$. If $F$ involves none of
$Y_0,\ldots,Y_{R-1}$ and satisfies $d(F),\dd(F)<M$, then
$F\in\Q[X]$.
\end{lemma}
\begin{proof}
Induct on the sum of the individual $Y$ degrees, treating zero separately.
Every nonzero $F_i=\partial_{Y_i}F$ satisfies the same degree bounds
because differentiation corresponds to $\partial_{E_i}$ after substitution.
Hence every $F_i$ belongs to $\Q[X]$. Subtracting $\sum_iY_iF_i$
from $F$ leaves a polynomial in $X$ alone. Identifying the names
$E_i$ and $Y_i$ after substitution gives
\[
 \sigma F-F=\sum_{i\ge R}X^{3^i}F_i .
\]
The intervals $[3^i,3^i+M)$ are disjoint for $i\ge R$, and the left
side has degree less than $M$. All the $F_i$ vanish.
\end{proof}

\begin{lemma}\label{peel}
Let $W_0,\ldots,W_R$ be polynomial matrices of the same size.
Suppose $W_{i+1}$ is independent of $Y_i$ and
\[
 W_i=Y_i^{D_i} W_{i+1}+V_i,\qquad \deg_{Y_i}V_i<D_i
 \quad(0\le i<R).
\]
Suppose also that every $X$ exponent in $W_R$ is divisible by $M=3^R$.
If a nonzero row $G$ satisfies $GW_0=0$ and $d(G),\dd(G)<M$, some
nonzero constant rational row $g$ satisfies $gW_R=0$.
\end{lemma}
\begin{proof}
Suppose the current row is $F$ with $FW_i=0$, and let
$b=\max_j\deg_{Y_i}F_j$. Comparing degrees in
$Y_i^{D_i}FW_{i+1}=-FV_i$ gives $\deg_{Y_i}(FW_{i+1})<b$.
Thus $\partial_{Y_i}^{b}F$ annihilates $W_{i+1}$, is nonzero, and
has lost the variable $Y_i$. Neither degree in $X$ increases, and
previously removed variables do not return. At the last step,
Lemma~\ref{short} makes the resulting row a polynomial in $X$ alone,
of degree less than $M$. In its product with $W_R$ the different
powers of $X$ in the row produce disjoint residue classes modulo $M$.
Each coefficient row therefore annihilates $W_R$. Choose a nonzero one.
\end{proof}

\subsection{Integral coordinates and translations}
Fix a finite alphabet $\A\subset\Q^r$, a positive integer $d_0$ clearing
all its denominators, and an integer $D\ge0$. Set
\[
 q_j=\prod_{i<j} T_i,\qquad
 v_j=(q_j,d_0q_jU_j),\qquad
 z_j=\left(\prod_{h=1}^D v_{j,\alpha_h}\right)_{\alpha\in\{0,\ldots,r\}^D}.
\]
These column vectors have integer coordinates. We use ordered products,
allowing duplicates, so the number of entries of $z_j$ is $s=(r+1)^D$.
When $D=0$ the unique product is $1$. Every $q_j^D P(U_j)$ with
$\deg P\le D$ is a fixed rational row applied to $z_j$. Indeed,
expand in monomials and fill unused positions with the first coordinate.
This statement includes constant terms.

Uniformly in the word, $q_j\le X_j^{1/2}$ and all partial sums are
bounded. In particular one may choose $c\ge0$ so that
\begin{equation}\label{size}
 q_j^D,\ \|z_j\|_\infty\le X_j^{c+o(1)} .
\end{equation}
One can take $c=D/2$ here. The formal proof uses the looser bound
$c=M_0D$ with $M_0\ge1$ large enough that $1+|d_0 a_{i,k}|\le A^{M_0}$
for all letters and coordinates.

For an integral vector $w$, let $L_w(Y)$ act by
$(v_0,v')\mapsto(Yv_0,Yv'+wv_0)$, and put
$B_w(Y)=L_w(Y)^{\otimes D}$ in the ordered product coordinates.
The leading coefficient is the identity in degree $D$. Moreover
\begin{equation}\label{both}
 z_{j+1}=B_{d_0a_j}(T_j)z_j,\qquad
 T_j^{2D}z_j=B_{-d_0a_j}(T_j)z_{j+1},
\end{equation}
since the two linear maps in opposite directions compose to $T_j^2 I$.

\subsection{Choosing where to cut}
Take a strictly increasing sequence of indices $n$ and, for each $n$,
any word of length $n+L$ in $\A$, with $L$ fixed. The words can be
unrelated. For every fixed $B\ge0$ put
\[
 j=n-B,\qquad
 K_B=\Q(X_j,T_j,\ldots,T_{n+L-1}).
\]
Make one diagonal selection as in Section~\ref{degrees}, including
simultaneously for every $B$ all coordinates of $z_{n-B}$, the power
and floors defining $K_B$, and the coordinates of the letters from
$n-B$ to $n+L-1$. We ignore the finitely many undefined terms for each
$B$. Each field is a rational
function field by Corollary~\ref{free}, applied with $m=3^{j+1}$,
and $K_B\subseteq K_{B+R}$ for every $R\ge0$.

\begin{prop}\label{cut}
Every rationally linearly independent subtuple of $z_n$ is linearly
independent over $K_0$ on this subsequence.
\end{prop}
\begin{proof}
Choose $B$ minimizing the dimension of the span of the coordinates of
$z_{n-B}$ over $K_B$. Call the minimum $p$, and select a basis $u$ of
$p$ coordinates at $j=n-B$. For every $R\ge0$ the coordinates of
$z_{j-R}$ and $z_j$ span the same space over $K_{B+R}$ by the
invertible transformations \eqref{both}. The $p$ entries of $u$ still
span it over this larger field, so its dimension is at most $p$.
Minimality at the cut $B+R$ gives the opposite inequality. Thus $u$
remains independent over $K_{B+R}$.

Clear the common denominator in the representation of $z_j$ in this
basis, giving $H z_j=W_Ru$ with $H\ne0$ and polynomial coefficients
from the variables of $K_B$. Choose $R$ large enough that
\[
 sc<3^R,\qquad sc<3^R\frac{\log b}{\log A}.
\]
Here and below $b$ is the denominator of the base. Use the polynomial
coordinates of $K_{B+R}$, starting at $X=X_{j-R}$, with
$Y_i=T_{j-R+i}$. In these coordinates the power at $j$ is $X^{3^R}$.
Consequently the entries of $W_R$ have only $X$ exponents divisible
by $3^R$ and contain none of $Y_0,\ldots,Y_{R-1}$.

Define the preceding matrices successively by
$W_i=B_{-d_0a_{j-R+i}}(Y_i)W_{i+1}$ for $i=R-1,\ldots,0$.
Thus $W_0u$ is a common nonzero scalar times $z_{j-R}$, and
the hypotheses on the matrices in Lemma~\ref{peel} hold.
They continue to hold after the same selection of rows at every step.

Choose any one further coordinate of $z_j$ and the $p$ basis coordinates.
At $j-R$ the corresponding $p+1$ coordinates are dependent over
$K_{B+R}$. Take a minimally dependent subtuple. The kernel for this
subtuple over the polynomial ring is principal, since its rational
function kernel is one-dimensional and clearing denominators primitively
gives a generator by Gauss's lemma. This also covers a zero coordinate
by itself. Lemma~\ref{degree} and \eqref{size} show that the generator
has both degrees less than $3^R$. Extend the row by zeros to the
$p+1$ chosen positions. It annihilates the corresponding rows of $W_0$
identically, by independence of $u$ and algebraic independence of the
window variables. Lemma~\ref{peel} now gives a nonzero rational relation
on these positions at $j$. Its coefficient on the further coordinate
cannot vanish because $u$ is independent. Hence $z_j$ is a rational
matrix times $u$.

Finally, move forward $B$ steps by \eqref{both}. We obtain $z_n=Vu$,
where $V$ is a polynomial matrix in $T_j,\ldots,T_{n-1}$ alone.
Write $T=(T_j,\ldots,T_{n-1})$ and $V=\sum_\alpha V_\alpha T^\alpha$
with rational matrices $V_\alpha$. Since $X_n=X_j^{3^B}$,
Corollary~\ref{free} at $j$ gives algebraic independence of $T$ over
$K_0$. For any row $h$ over $K_0$ we therefore have
\[
 hz_n=0\quad\Longleftrightarrow\quad hV=0
 \quad\Longleftrightarrow\quad hV_\alpha=0\ \text{for every }\alpha,
\]
where the first equivalence uses independence of $u$ over $K_B$.
Restricting $h$ to any prescribed set of positions gives a rational
linear system whose rank is unchanged by extension to $K_0$.
This proves the proposition.
\end{proof}

\section{Optimal delay in the polynomial test}\label{test}

For a real base $A>1$ and integers $r\ge1$, $D,L\ge0$, call $L$ a
\emph{sufficient delay} if the following holds. For every finite
$\A\subset\Q^r$, every $P\in\Q[Z_1,\ldots,Z_r]$ of total degree at most
$D$ and every real $C>0$, there exists $n_0$ such that for all
$n\ge n_0$ and all words in $\A^{n+L}$,
\begin{equation}\label{delaytest}
  |P(U_{n+L})|\le C/X_{n+L}\quad\Longrightarrow\quad P(U_n)=0 .
\end{equation}
Thus $n_0$ may depend on $\A,P,C$ as well as on $A,r,D,L$.

\begin{theorem}\label{prefix}
Let $A>1$ be rational and nonintegral, and let $r\ge1$, $D,L\ge0$
be integers. Then $L$ is a sufficient delay if and only if
\[
 3^{L+1}>h_r(D),\qquad
 h_r(D)=
 \begin{cases}
 D & (r=1),\\
 D+\fl{D/3} & (r\ge2).
 \end{cases}
\]
The inequality is necessary for every real $A>1$.
\end{theorem}

For instance $h_1(7)=7$ and $h_2(7)=9$. The least delays are therefore
one and two, respectively, for a nonintegral rational base. The construction
below with $P=Z_1(Z_1^3-Z_2)^2$ shows why equality at $3^2=9$
does not suffice.

\begin{proof}[Proof of necessity]
Let $A>1$ be real and suppose $3^{L+1}\le h_r(D)$. For each $n\ge1$
put $Y=X_{n-1}$, so $X_{n+L}=Y^{3^{L+1}}$. In each word we set all
unspecified letters to zero.

If $3^{L+1}\le D$, put the all-ones vector at $n-1$ and take
$P(Z)=Z_1^D$. Then
\[
 0<P(U_n)=P(U_{n+L})=T_{n-1}^{-D}\le 2^D/X_{n+L}.
\]
In the remaining case $D<3^{L+1}\le h_r(D)$ forces $r\ge2$ and $D\ge3$,
so $L\ge1$.
Put the first two standard basis vectors at $n-1$ and $n$, respectively.
With $m=\fl{D/3}$ and $d=D-3m$ take
\[
 P(Z)=Z_1^d(Z_1^3-Z_2)^m .
\]
We have $P(U_n)=T_{n-1}^{-D}>0$. Since
$0\le T_n-T_{n-1}^3\le Y^3-\fl{Y}^3\le 3Y^2$, we obtain
\[
 |T_{n-1}^{-3}-T_n^{-1}|
 =\frac{T_n-T_{n-1}^3}{T_{n-1}^3 T_n}\le 48Y^{-4}.
\]
It follows that
\[
 |P(U_{n+L})|\le 2^d\cdot48^m Y^{-(d+4m)}
 \le 2^d\cdot48^m/X_{n+L},
\]
as $d+4m=D+m$. In both cases a fixed alphabet, polynomial and positive
constant give failures for every $n\ge1$, including at equality in
$3^{L+1}\le h_r(D)$.
\end{proof}

\begin{remark}\label{delay}
The delay cannot in general be zero, however small $C>0$ is.
For any real $A>1$, take the binary word of length $n$ with a single
one in its last position and put $P(Z)=Z^4$. Since $X_n=X_{n-1}^3$,
for all sufficiently large $n$ we have
\[
  0<P(U_n)=T_{n-1}^{-4}\le 16X_{n-1}^{-4}<C/X_n .
\]
\end{remark}

\subsection{Degree after clearing the denominators}
We now bound how much of the leading degree can be lost to cancellation.
For integers $1\le B\le M$ set $e_i=3^i$ for $0\le i<M$.
As in Section~\ref{degrees}, $\dd$ measures the degree in $X$ after
substitution of $X^{e_i}+E_i$ for $Y_i$, with the $E_i$ independent
indeterminates.

\begin{lemma}\label{cleared}
Let $H\in\Z[t_0,\ldots,t_{M-1}]$ have total degree at most $D$.
Suppose some $\tau\in\Q^M$ satisfies $\tau_i=0$ for $i\ge B$ and
$H(\tau)\ne0$. Put
\[
 F(Y)=\left(\prod_{i<M}Y_i^D\right)H(Y_0^{-1},\ldots,Y_{M-1}^{-1}),
 \qquad N=D\sum_{i<M}e_i .
\]
Then $F$ is a nonzero polynomial and
\[
 \dd(F)\ge N-3^{B-1}(D+\fl{D/3}).
\]
If $H=Q(\sum_{i<M}a_it_i)$ with $a_i\in\Z$ and $Q\in\Z[Z]$ of
degree at most $D$, then $\dd(F)\ge N-3^{B-1}D$.
\end{lemma}

\begin{proof}
For $i<M-1$ write $V_i=t_i^3-t_{i+1}$. The products
\[
 t^b\prod_{i<M-1} V_i^{c_i},\qquad
 b,c\in\N^M,\quad |b|+3|c|\le D,
\]
with $b_i<3$ for $i<M-1$ and $c_{M-1}=0$ span the polynomials of
degree at most $D$ over $\Z$. Here $|b|=\sum_i b_i$, and $b_{M-1}$
has no digit restriction.
Indeed, in each monomial replace any available $t_i^3$ with
$V_i+t_{i+1}$. Each branch decreases the number of ordinary $t$ factors
and preserves the bound on $|b|+3|c|$. Collect identical products in
the resulting expansion of $H$ and discard zero coefficients.

After clearing the denominators, the numerator of one product is
\[
 \prod_{i<M}Y_i^{D-b_i-3c_i-c_{i-1}}
 \prod_{i<M-1}(Y_{i+1}-Y_i^3)^{c_i},\qquad c_{-1}=0 .
\]
All exponents are nonnegative by the degree bound. After substitution,
$Y_{i+1}-Y_i^3$ has leading term $-3E_iX^{2e_i}$ because $e_{i+1}=3e_i$.
Hence the displayed numerator has leading term
\[
 (-3)^{|c|}E^c X^{N-w(b,c)},\qquad
 w(b,c)=\sum_{i<M}e_i(b_i+4c_i).
\]
At a fixed weight, different $c$ give distinct error monomials.
For a fixed $c$ the weight determines $\sum_i3^ib_i$, hence $b$ by
successive division by three, with the final quotient giving $b_{M-1}$.
Thus the terms of least weight contribute a nonzero leading coefficient
to $\sigma F$, giving $\dd(F)=N-\min w$ over the products that occur.

At least one product in the expansion is nonzero at $\tau$.
For this product $b_i=c_i=0$ whenever $i\ge B$. If $B<M$, the factor
$V_{B-1}$ takes the value $\tau_{B-1}^3$. Thus
\[
 \min w\le w(b,c)\le 3^{B-1}(|b|+4|c|)
 \le 3^{B-1}(D+\fl{D/3}),
\]
which proves the first bound.

For the second bound write $\ell=\sum_i a_it_i$ and $J=\prod_i Y_i$.
If $Q(0)\ne0$, the constant term of $Q$ alone contributes in degree $N$.
Otherwise $\ell(\tau)\ne0$, so the least $i$ with $a_i\ne0$ satisfies
$i<B$. The numerator $J\ell(Y^{-1})=\sum_j a_j\prod_{k\ne j}Y_k$
has leading term $a_iX^{\sum_j e_j-e_i}$ after substitution. Thus
$J^{D-k}(J\ell(Y^{-1}))^k$ has degree $N-ke_i$ after substitution.
These degrees are distinct for $0\le k\le D$, and each is at least
$N-3^{B-1}D$.
\end{proof}

\subsection{A window containing both partial sums}
\begin{proof}[Proof of sufficiency in Theorem~\ref{prefix}]
Fix $A\in\Q\setminus\Z$, $A>1$, and suppose $3^{L+1}>h_r(D)$.
Fix $\A,P,C$ as in the definition. Take $d_0$, $s=(r+1)^D$ and the
height bound $c$ from Section~\ref{projection}. Choose $B\ge1$ with
\begin{equation}\label{pastlength}
 3^{B-1}(3^{L+1}-h_r(D))>sc+1.
\end{equation}
We move the cut back $B$ terms from $n$, keeping the delay $L$ fixed.

Suppose there are failures of~\eqref{delaytest} at a strictly increasing
sequence of indices $n\ge B$, with a possibly different word for each.
Apply Proposition~\ref{cut} with prefix length $j=n-B$ and window
length $M=B+L$. Write $x=X_j$ and $y_i=T_{j+i}=\fl{x^{3^i}}$ for
$0\le i<M$. On the selected subsequence we may fix the letters
$a'_i=a_{j+i}$ of the window. Choose a basis $u$ of the rational span
of the coordinate sequences of $z_j$ from among those sequences.
Its $p\le s$ entries are linearly independent over
$K=\Q(x,y_0,\ldots,y_{M-1})$ by the proposition. We have $z_j=Wu$
for a fixed rational matrix $W$ and $\|u\|_\infty\le x^{c+o(1)}$.

Expand $q_j^D P(U_j+Z/d_0)$ in the $r$ indeterminates $Z$.
Each coefficient is a fixed rational row applied to $z_j$, by the
ordered product construction in Section~\ref{projection}. Substitute
$z_j=Wu$ and clear the rational constants by a fixed positive integer
$k$. This gives a row $Q$ of $p$ integral polynomials of total degree
at most $D$ such that
\[
 k q_j^D P(U_j+Z/d_0)=Q(Z)u .
\]
The identity holds for every sufficiently late word on our subsequence.
Put
\[
 H(t)=Q\left(\sum_{i<M} d_0a'_i t_i\right),\qquad
 F(Y)=\left(\prod_{i<M} Y_i^D\right)H(Y_0^{-1},\ldots,Y_{M-1}^{-1}).
\]
Both rows have integral coefficients. For one sufficiently late
failing word take $\tau_i=1/y_i$ for $i<B$ and $\tau_i=0$ for $i\ge B$.
Evaluating $u$ at that index gives
$H(\tau)u=k q_j^D P(U_n)\ne0$. Hence some entry of the fixed row $H$
is nonzero at this rational point. When $r=1$ it is a polynomial in
a single homogeneous linear form. Lemma~\ref{cleared} therefore gives
\[
 F\ne0,\qquad \dd(F)\ge N-3^{B-1}h_r(D),\qquad N=D\sum_{i<M}3^i.
\]

Now use all $M$ reciprocals along the subsequence. Since $j+M=n+L$,
$X_{j+M}=x^{3^M}$ and $q_{j+M}^D\le q_j^D x^N$, we have
\[
 |F(y)u|=k q_{j+M}^D |P(U_{j+M})|
 \le k C q_j^D x^{N-3^M}
 \le x^{N+c-3^M+1+o(1)}
\]
by~\eqref{size}, absorbing $kC$ in one power of $x$.
Lemma~\ref{graph} implies
\[
 N-3^{B-1}h_r(D)-(p-1)c\le N+c-3^M+1 .
\]
Thus $3^{B-1}(3^{L+1}-h_r(D))\le pc+1\le sc+1$, contrary
to~\eqref{pastlength}. This proves the uniform assertion over words.
\end{proof}

\section{Algebraic independence}\label{limit}
It suffices to exclude nonzero rational polynomial relations. A relation
over $\overline{\Q}$ would give one over $\Q$ by multiplying the conjugate
polynomials over a finite normal extension containing their coefficients.
Necessity was observed after Theorem~\ref{family}.

\subsection{Nonintegral rational bases and sparse real series}
\begin{proof}[Proof of sufficiency in these two cases]
Assume~\eqref{detect}. We may take $r\ge1$ since the empty family is
independent. If a rational polynomial $P$ of degree at most $D$ vanishes
at $U$, we first show that $P(U_j)=0$ for every sufficiently large $j$.
For a nonintegral rational base choose $L$ with $3^{L+1}>h_r(D)$.
The tail bound and boundedness of the partial sums give
$|P(U_{j+L})|\le C/X_{j+L}$ for some $C>0$. Theorem~\ref{prefix}
gives the desired equality at $j$.

For the second hypothesis, take any real $A>1$ and fix $L\ge1$
with $3^L>D/2$. When $a_n\ne0$ and $n$ is large,
the next $L$ rows vanish, so
\[
  |P(U_{n+1})|\ll_P X_{n+1+L}^{-1}=X_{n+1}^{-3^L}.
\]
Yet a nonzero value has absolute value at least a fixed positive
multiple of $q_{n+1}^{-D}\ge X_{n+1}^{-D/2}$, by clearing the
denominators of $P$ and the alphabet. Thus $P$ vanishes just after
each sufficiently late nonzero row. The intervening partial sums are
unchanged. This proves the assertion in both cases.

Let $v$ occur infinitely often and expand
$P(Z+tv)=\sum_{k=0}^D P_k(Z)t^k$. We show successively that
$P_k(U)=0$. This is known for $k=0$. If it holds for all smaller
indices, their values at $U_j$ are eventually zero. Along the indices
with $a_j=v$ one then has
\[
 0=T_j^k P(U_{j+1})
   = P_k(U_j)+\sum_{l>k} T_j^{k-l} P_l(U_j)
\]
for large $j$. Taking the limit proves the inductive assertion.
Hence $P(U+tv)=0$ for all rational $t$.

Translation by a rational multiple of $v$ therefore preserves the
ideal of rational polynomials vanishing at $U$. The recurrent vectors
span $\Q^r$, so iteration gives $P(U+w)=0$ for every $w\in\Q^r$.
Density forces $P=0$.
\end{proof}

\subsection{Integer bases and arbitrary integer ratios}
\begin{proof}[Completion of the proof of Theorem~\ref{family}]
Let $B,d\ge2$ be integers. For $P\in\Q[Z_1,\ldots,Z_r]$ of degree $D$
write
\[
 R_N(P)=P\left(\sum_{n<N}a_n X^{d^{n+1}}\right).
\]
We will isolate a nonzero coefficient, with gaps on both sides long
enough to preclude cancellation at $X=1/B$.

Write $s(m)$ for the sum of the base-$d$ digits of $m$. Every exponent
$m$ occurring in $R_N(P)$ has $s(m)\le D$, since it is a sum of at
most $D$ powers of $d$. Equality excludes carries, so then $m<d^{N+1}$.

For fixed $P$ the coefficients of all $R_N(P)$ lie in a finite
set. Induct on monomials. Multiplication by one coordinate
requires summing over $j$ with $d^j\le m$ and $s(m-d^j)\le k$, where
$k$ is the degree before multiplication. There are at most
$(k+2)(k+1)$ choices. Indeed $s(m)\le k+1$ and
\[
 j\longmapsto \bigl(s(m\bmod d^j),s(m-d^j)\bigr)
\]
is injective on these choices. If $i<j$ have the same first component,
the residues coincide. Writing $m=q d^j+(m\bmod d^j)$ gives
$s(m-d^i)-s(m-d^j)=s(d^{j-i}-1)>0$. This proves the assertion since the
rows $a_n$ also lie in a finite set.

Assume \eqref{detect} and $P\ne0$. For every $\ell\ge1$ there is an
$m$ with $s(m)=D$, $d^{\ell+1}\mid m$ and $[X^m]R_N(P)\ne0$ for
all large $N$. For constants take $m=0$. For $D>0$, some recurrent
row $v$ gives $\deg D_v P=D-1$, where $D_v$ is the directional
derivative. Otherwise every partial derivative of the top homogeneous
part would vanish, since the recurrent rows span $\Q^r$.
Apply induction to $D_vP$ to obtain an exponent $t$. Choose a
sufficiently late $a_N=v$ with $N\ge\ell$ and $H=d^{N+1}>t$. Then
\[
 R_{N+1}(P)\equiv R_N(P)+X^H R_N(D_vP)\pmod{X^{2H}}.
\]
At $m=H+t$ the first term has zero coefficient, since $s(m)=D$ and
$m\ge H$. The second gives a nonzero coefficient which remains
unchanged, as $m<2H\le dH$.

Put $G=d^\ell$. If $0<|j-m|<G$ and $j\ge0$, then $s(j)>D$.
This is immediate on the right. On the left write $m=d^{\ell+1}(q+1)$.
Then $j=d^{\ell+1}q+(d-1)d^\ell+(G-(m-j))$ has digit sum at least
$s(q)+2>s(q+1)$.

Choose a common denominator $Q$ so that the coefficients of $Q R_N(P)$
are integers bounded in absolute value by $M$, uniformly in $N$.
Choose $\ell$ with $M<B^G$ and $MB^{-G}/(1-B^{-1})<1/2$, then
choose $m$ as above. In $QB^m R_N(P)(1/B)$ the terms of degree
at most $m$ give an integer congruent modulo $B^G$ to the nonzero
coefficient at $m$. That integer has absolute value at least one.
The remaining tail has absolute value below $1/2$. Since $m$ is
fixed as $N\to\infty$, the polynomial values cannot tend to zero.
\end{proof}

\section{The finite exponent spectrum}\label{digitspectrum}
Write $b_n=\mathbf1_{\{a_n\ne0\}}$ and
\[
 r_n=\frac{2}{3^n}\sum_{j<n}b_j3^j
     = (0.\,2b_{n-1}\,2b_{n-2}\cdots 2b_0)_3.
\]
Here each $2b_j$ denotes one digit. The recursion
$r_{n+1}=(2b_n+r_n)/3$ gives $r_n\in C$ and $T(r_{n+1})=r_n$.
Theorem~\ref{main} gives
\begin{equation}\label{liminfr}
 \mu(U)=\limsup_{\substack{n\to\infty\\b_n=1}}\frac{2}{r_n}
       =\frac{2}{\liminf_{n\to\infty}r_n},
\end{equation}
with $2/0=+\infty$. Indeed, during any run of omissions $r_n$ decreases
until the next retained index.

\begin{proof}[Proof of Theorem~\ref{spectrum}]
Suppose that $\mu(U)=2/t$ with $t>0$. Choose $n_j\to\infty$ with
$r_{n_j}\to t$. Then $t\in C$. For fixed $i$ the continuity of $T$ on
$C$ gives $T^i(t)=\lim_j r_{n_j-i}\ge t$.

Conversely, write $t=(0.\,2d_1\,2d_2\cdots)_3$ with $d_i\in\{0,1\}$,
and suppose $T^i(t)\ge t$ for every $i$. Fill the positions from $k^2$
through $(k+1)^2-1$ with the word
\[
 \underbrace{1\cdots1}_{k+1}\ d_kd_{k-1}\cdots d_1
 \qquad(k=0,1,\ldots).
\]
We allow any zeros to be changed to ones, provided infinitely many
whole words remain unchanged. Let $s=k^2+k+1$. Then
$r_s\ge1-3^{-(k+1)}$. For $0\le i\le k$,
\[
 r_{s+i}\ge T^{k-i}(t)-3^{-k}\ge t-3^{-k}.
\]
Indeed, the inequality starts with $T^k(t)\le1$, and prepending the
next digit divides the error by three. Any change from zero to one
increases the result. Along the initial ones of the next word the
values cannot decrease. Thus $\liminf r_n\ge t$. At the end of each
unchanged word the first $k$ ternary digits of $r_{(k+1)^2}$ agree
with those of $t$. This gives the opposite inequality and proves the
claim by \eqref{liminfr}.
\end{proof}

To see \eqref{bands}, a run of $k$ omissions gives $r_n\le3^{-k}$
at its end. In particular unbounded gaps give infinite exponent.
If every sufficiently late word of length $k+1$ contains a one, each
successive group of $k+1$ digits, read backwards from position $n-1$,
contributes at least $2\cdot3^{-j(k+1)}$ for group $j=1,2,\ldots$
as long as it lies in this tail. Hence
$\liminf r_n\ge 2/(3^{k+1}-1)$. Taking every $(k+1)$st term attains
the upper bound.

For the lower endpoint, suppose runs of $k$ omissions occur arbitrarily
late and, for each fixed $L\ge k$, every sufficiently late window of
length $L$ contains at most $k$ omissions. The smallest contribution
of the last $L$ digits occurs when the $k$ most recent terms are missing.
Thus $r_n\ge3^{-k}-3^{-L}$ for large $n$. Letting $L\to\infty$ gives
$\liminf r_n=3^{-k}$ and $\mu(U)=2\cdot3^k$. For example, in the
one-based indexing of Theorem~\ref{main} omit the $k$ terms starting
at $2^u$ for any infinite set of integers $u\ge0$.

The orbit condition is related to the description of bifurcation
parameters for interval maps with a hole at zero
\cite[Proposition~2.3]{KKLL}. For expanding circle maps,
Carminati and Tiozzo \cite[Proposition~4 of the preprint]{CT}
index the complementary intervals of the bifurcation set by Lyndon
rationals. The midpoint test of Section~\ref{gaptest} works directly
with the closed ternary Cantor set and the endpoint convention of
Section~1. The reversed words above
realize the orbit condition by supports of reciprocal floor series.

\subsection*{Dimension and measure}
Put $s=\log 2/\log 3$ and $E=\{t\in C:t>0,\ T^i(t)\ge t\ (i\ge0)\}$.
The map $t\mapsto2/t$ is an involution and is Lipschitz on each
$[1/n,\infty)$. By countable stability it suffices to prove the
dimension and measure assertions for $E$.

For $\epsilon>0$ put $K=\{t\in C:T^i(t)\ge\epsilon\ (i\ge0)\}$.
This is compact and $\mathcal H^s(K)<\infty$, since $C$ is covered by
$2^n$ intervals of length $3^{-n}$. Define
\[
 \Phi(B)=(B/3)\cup((2+B)/3).
\]
Then $K\subseteq\Phi(K)$ by forward invariance, and
$\mathcal H^s(\Phi(B))\le 2\cdot3^{-s}\mathcal H^s(B)=\mathcal H^s(B)$.
For $3^{-n}<\epsilon$, the set $\Phi^n(K)$ contains the two disjoint
sets $K$ and $3^{-n}K$. Consequently
\[
 (1+3^{-ns})\mathcal H^s(K)\le\mathcal H^s(\Phi^n(K))
   \le\mathcal H^s(K),
\]
so $\mathcal H^s(K)=0$. Taking $\epsilon=1/m$, $m\ge1$, covers $E$ by
countably many such null sets.

For the reverse dimension bound fix $b\ge1$. Start a ternary expansion
with $b+1$ zeros. Follow them by successive blocks consisting of a
$2$ and $b$ free digits from $\{0,2\}$. The resulting point is at most
$3^{-(b+1)}$, whereas every positive shift has a $2$ among its first
$b+1$ digits. Thus all these points lie in $E$.
Reading only the free digits and dividing each by two gives a binary
expansion. This defines a surjection onto $[0,1]$ that is H\"older
continuous with exponent $\gamma=sb/(b+1)$. Indeed, if the first
different free digit has index $i$ starting at zero, the images are at
distance at most $2^{-i}$. The original points are separated by at least
$3^{-(b+3+i+\lfloor i/b\rfloor)}$, since two different ternary digits
leave a middle-third gap. The H\"older bound follows from
$3^{\gamma(1+1/b)}=2$. Hence $1\le\dim_H E/\gamma$. Letting
$b\to\infty$ gives $\dim_H E=s$.

\section{Gaps and individual bands}\label{gaptest}

\subsection{A finite test for a gap}
Use $E$ from Section~\ref{digitspectrum}. Extend the digit shift by
$D(x)=3x$ for $x\le1/3$ and $D(x)=3x-2$ otherwise. For $0<x\le1$,
membership in $E$ is equivalent to $D^j(x)\ge x$ for all $j$.
Indeed, a visit to the open middle third makes the next iterate negative.
Avoiding that third forever is the closed Cantor condition.

For each pair of positive integers $n,m$ with $2m<3^n$ put
\[
 a=\frac{2m-1}{3^n},\qquad b=\frac{2m}{3^n-1},\qquad z=\frac{a+b}{2}.
\]
Output $(2/b,2/a)$ exactly when
\begin{equation}\label{drop}
 D^j(z)\ge z\quad(0\le j<n),\qquad
 D^n(z)<z,\qquad 3^nz-D^n(z)=2m .
\end{equation}
For example $n=3,m=4$ gives the gap in Theorem~\ref{bandspec}.

\begin{proof}[Proof of the gap assertion]
For $x\in(0,1]\setminus E$ put $u_j=D^j(x)$ and let $n$ be the first
index with $u_n<x$. The integer $3^nx-u_n$ is positive and even,
say $2m$. Since $u_n>-1$, we have $2m<3^n$. The corresponding
endpoints satisfy $a<x<b\le1$.

Continue the first $n$ affine branches along the orbit of $x$, writing
$f_j(y)=u_j+3^j(y-x)$. Thus $f_n(a)=-1$ and $f_n(b)=b$.
We check that no earlier branch changes for $a<y\le b$.
For $1\le j<n$,
\[
 3^{n-j}(u_j-x)=u_n-u_{n-j}+2h,\qquad h\in\Z .
\]
The left side is nonnegative and $u_n<u_{n-j}$, hence $h\ge1$.
As $u_{n-j}\le1$, the left side is at least $u_n+1$, giving
$f_j(a)\ge x$. Also $3^n(b-x)=b-u_n\le1-u_n$. Iterating
$1-u_{i+1}\le3(1-u_i)$ gives $1-u_n\le3^{n-j}(1-u_j)$, hence
$f_j(b)\le1$. By linearity $y\le f_j(y)\le1$ for $a\le y\le b$,
using the slope $3^j$ on $[x,b]$.

At every step the two candidate images differ by two. The chosen
image is the unique one in $(-1,1]$. Thus the iterates agree with
$f_j$ up to step $n$ throughout $(a,b]$. At $a$ the last image
is $1$ instead of $-1$. Consequently $a,b\in E$, since $1$ is fixed
and $b$ returns to itself. The interior points all drop for the first
time at $n$, with $3^ny-D^n(y)=2m$. This includes the midpoint.
Conversely, starting at any midpoint passing \eqref{drop} gives just
this interval. Applying $t\mapsto2/t$ proves the assertion.
\end{proof}

\subsection{Dimension within a band}
\begin{proof}[Proof of the remaining assertions of Theorem~\ref{bandspec}]
Fix $k\ge1$. The equation for $\lambda_k$ has a unique solution
by strict decrease from $k+1$ to zero on $[1,\infty)$.
Write $\lambda=\lambda_k$, $s=s_k$ and $\rho=1/\lambda$.
In the $t$ coordinate the band is
\[
 E_k=E\cap[\beta,3^{-k}],\qquad \beta=\frac2{3^{k+1}-1}.
\]
Reciprocation is bi-Lipschitz here. Every shift of $t\in E_k$ is
at least $\beta>3^{-(k+1)}$, so at most $k$ zeros can occur in
succession. Code the word $0^i2$ by the symbol $i$, $0\le i\le k$.
Prepending this symbol applies $\psi_i(t)=(2+t)/3^{i+1}$.
The compact set $F$ of all such sequences has minimum $\beta$,
the fixed point of $\psi_k$. The covers by cylinders of symbol
length $n$ have maximal diameter at most $3^{-n}$ and total
$s$-cost at most $(\sum_{i=0}^k3^{-(i+1)s})^n=1$.

To see why the critical measure vanishes, take $\epsilon>\beta$ and
let $K$ be the compact subset of $F$ whose every symbol shift is at
least $\epsilon$, including the original number. For
$\Phi(B)=\bigcup_{i=0}^k\psi_i(B)$ we have $K\subseteq\Phi(K)$ and
$\mathcal H^s(\Phi(K))\le\mathcal H^s(K)$. For large $n$ the copy
$\psi_k^n(K)$ is disjoint from $K$, since it approaches $\beta$.
Both lie in $\Phi^n(K)$, so
\[
 (1+3^{-n(k+1)s})\mathcal H^s(K)\le\mathcal H^s(K)<\infty .
\]
Taking $\epsilon=\beta+1/j$ for all positive $j$ covers
$E_k\setminus\{\beta\}$ by countably many such null sets.

For the lower bound we must enforce minimality among shifts.
Fix an integer $b\ge1$. Begin with $b+1$ copies of the symbol $k$,
then a $0$. Append an arbitrary symbol sequence, inserting a $0$
after every group of $b$ free symbols. Larger symbols correspond
to smaller ternary numbers. Only the initial run has $b+1$ copies
of $k$, so every proper symbol shift is larger. A shift inside a
symbol starts with fewer than $k$ zero digits and is also larger.
Thus the encoded point is in $E_k$.

Decode the free symbols by repeatedly subdividing $[0,1]$ into
intervals of relative lengths $\rho^{i+1}$, $0\le i\le k$. This
defines a surjection onto $[0,1]$. If two free sequences first
differ after $j$ common symbols using $L$ ternary digits, their
decoded points are at distance at most $\rho^L$. Their encoded
points are at distance at least
$c_{k,b}3^{-L-\fl{j/b}}$, since the next different digit occurs
within $k+1$ places after the common part. Since $j\le L$, the
decoder is H\"older of order $sb/(b+1)$. Letting $b\to\infty$
gives the lower bound. For $k=1$ the equation is $\lambda^2=\lambda+1$.
\end{proof}

\section{Formal verification}
The Lean library \cite{Lean} proves irrationality for every real $A>1$
in \code{ReciprocalFloorSeries.}\allowbreak\code{irrational\_series}.
The following declarations are in the
namespace \code{FloorAdelic}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Result & Declaration \\ \hline
Theorem~\ref{main} & \code{exponent\_eq}\\
Theorem~\ref{family}, all rational bases & \code{rational\_independence\_iff}\\
Theorem~\ref{family}, sparse real-base case & \code{sparse\_independence\_iff}\\
Lower endpoint for sparse omissions & \code{thin\_exponent}\\
Theorem~\ref{spectrum}, characterization & \code{spectrum\_iff}, \code{template\_exponent}\\
Dimension and measure & \code{finiteSpectrum\_dim}, \code{finiteSpectrum\_null}\\
Bands and endpoints & \code{exponent\_band}, \code{residue\_exponent}, \code{deletion\_exponent}\\
Proposition~\ref{separation}, all large $m$ & \code{power\_separation\_rat}\\
Theorem~\ref{prefix} & \code{optimal\_delay}\\
Sufficiency and necessity & \code{sharp\_prefix\_estimate}, \code{delay\_lower}\\
Degree seven & \code{seventh\_degree}\\
Lemma~\ref{cleared} & \code{Homogeneous.sharp\_order}\\
One linear form & \code{Homogeneous.sharp\_order\_scalar}\\
Restoring omitted terms & \code{Follows.growth\_eq}\\
Theorem~\ref{bandspec}, gaps & \code{spectrumGap\_iff}, \code{finiteSpectrum\_gaps}\\
Individual bands & \code{spectrumBand\_dim}, \code{spectrumBand\_null}\\ \hline
\end{tabular}
\end{center}
The file \code{adelic/SeriesReview/Challenge.lean} gives independent
statements using only mathlib for the exponent formula, the rational
and integer independence criteria, the shift characterization and the
optimal delay. Its \code{SeriesCertificate.delay} spells
out~\eqref{delaytest} directly in terms of finite sums and floors.
For integers $B,d\ge2$ see
\code{ReciprocalFloorSeries.Family.integer\_independence\_iff}.
The Fredholm decomposition for periodic coefficients is
\code{periodic\_decomposition}. The two recurrent rows in Section~1 are treated in
\code{adelic/CommonSupport.lean}, and Remark~\ref{delay} in
\code{adelic/Delay.lean}.
For Zhang's formula in the cubic case see
\code{integer\_base\_exact}, with the opening example in
\code{integer\_base\_ones\_tsum}.

The formal proof selects generators on successive infinite subsets
and compares local bounds using ultrafilters. It uses the affine
Subspace Theorem from \cite{ST} and the weighted polynomial spaces
from \cite{Rigidity}, including \code{Mixed.log\_growth} for
\eqref{growth}. It constructs the rows of Lemma~\ref{frame} over an
integral polynomial ring. In Proposition~\ref{cut} it minimizes over
both cuts and infinite restrictions. The proof of Theorem~\ref{prefix}
uses the extra unit in~\eqref{pastlength} to absorb fixed constants.

\subsection*{Disclosure}
OpenAI Codex assisted with proofs, formalized them in Lean and drafted the text.
GPT~6.3 Astra suggested the integer-base criterion, the spectrum and its
critical measure, the gap around seven and the band dimensions. Astra
also suggested the optimal delay formula and the two-variable
counterexample in Theorem~\ref{prefix}.
Gemini Carbon suggested deleting blocks of consecutive terms.

\end{document}